\documentclass[11pt]{article}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[letterpaper,margin=1.02in]{geometry}
\usepackage{graphicx,flafter,float}
\makeatletter
\renewcommand{\maketitle}{\begin{center}
{\LARGE\bfseries\@title\par}\vspace{.75em}
{\large\@author\par}\end{center}\vspace{.15em}}
\makeatother
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\newcommand{\Title}{Macroscopic work tails under smooth driving on a single spin}
\hypersetup{pdftitle={Macroscopic work tails under smooth driving on a single spin},pdfauthor={Mark Gladden - Astra models}}
\newtheorem{thm}{Theorem}[section]\newtheorem{lem}[thm]{Lemma}
\numberwithin{equation}{section}
\newcommand{\tr}{\operatorname{Tr}}\newcommand{\ad}{\operatorname{ad}}
\newcommand{\R}{\mathbb R}\newcommand{\E}{\mathbb E}\newcommand{\Pp}{\mathbb P}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{\Title}\author{Mark Gladden - Astra models\\[3pt]\small EQP.ai research laboratory}\date{}
\begin{document}\maketitle
\begin{abstract}
A smooth drive applied to one spin need not make extensive work superexponentially rare. On open dyadic squares we bound the probability of a positive energy gain of at least a fixed fraction of the volume between two exponentials in the volume, although every fixed absolute work moment stays bounded. At a transverse-field Ising interaction the bounds hold on every sufficiently large dyadic square; for almost every parameter in each fixed finite-dimensional affine family of bounded finite-range deformations through it, they hold on a subsequence. Fix any nonzero real smooth pulse profile supported compactly inside the driving interval, including one with zero integral. For almost every fixed duration-amplitude pair, the driven event is at least the ideal one-spin operation's event probability times a subexponential factor on the same sizes, simultaneously at all fixed finite nonnegative inverse temperatures. We prove this one-sided comparison by weighting the Fourier filter with the ideal event and controlling the exact nonlinear propagator by a factorial Dyson estimate and the polynomial Remez inequality. In finite-range chains and fixed-width ladders the extensive tail is superexponentially small. No ordinary thermodynamic pressure limit is claimed.
\end{abstract}

\section{Which work is local?}
Drive one spin in an interacting system, allow the background dynamics to run, and switch the drive off. If the applied field has bounded total variation, the energy-change operator $U^\dagger H U-H$ has bounded norm. It is tempting to conclude that an extensive positive work value is impossible. But when work is measured by projective energy measurements before and after the drive, a transition from $E_n$ to $E_m$ is weighted by $|U_{mn}|^2$. A norm bound on the energy-change operator does not set distant off-diagonal matrix elements to zero. The question is how small their \emph{total probability} must be at energy differences proportional to volume.

In one dimension a fixed-duration local drive has a superexponential tail at this scale. On a square, even at infinite temperature, the change from superexponential to exponential rarity can occur without increasing the strength, duration or support of the applied field. A particularly sharp test uses a pulse with equal and opposite lobes: in the absence of background dynamics the pulse acts as the identity. The right panel of Figure~\ref{fig:pulses} gives such a profile in the theorem's test class. It does not assert that a typical pulse outcome changes the energy density appreciably.

\paragraph{Protocol.}
Write $H|n\rangle=E_n|n\rangle$, $p_{\beta,n}=e^{-\beta E_n}/\tr e^{-\beta H}$, and $\rho_\beta=\sum_n p_{\beta,n}|n\rangle\langle n|$. For a unitary $V$, the two-projective-measurement (TPM) work law and its moment generating function are
\begin{align}
 \Pp_\beta^V(W\in S)
   &=\sum_{m,n} p_{\beta,n}|V_{mn}|^2\,\mathbf{1}_{E_m-E_n\in S}, \label{eq:tpm}\\
 M_\beta^V(s)&=\tr\big(\rho_\beta V^\dagger e^{sH} V e^{-sH}\big).
 \label{eq:mgf}
\end{align}
The sums over degenerate energy spaces make the quantities independent of the bases chosen within them. The ideal operation is $V=A=Z_r$, a single-site Pauli matrix. For the smooth drive, prescribe a nonzero real $f\in C_c^\infty(0,1)$ and define
\begin{equation}
 \partial_u U(u)=-i\tau[H+a f(u) A]U(u),\qquad U(0)=I,\quad 0\le u\le1.
 \label{eq:evol}
\end{equation}
Here $\tau>0$ is physical duration, $u=t/\tau$, $a\in\R$ is amplitude, and the drive unitary is $U=U(1)$. We use units with $\hbar=1$. This protocol does not assert that $U$ is a tensor-factor-local unitary or approximates $A$ in operator norm.

\paragraph{Square family.}
Let $Q_L$ be the open $L\times L$ square with spin $1/2$ at each site, $L=2^k$ with $k\ge1$, $N=L^2$. Fix a site $r=r_L$ in its central plaquette. For $J,h>0$, take
\begin{equation}
 H_L(\lambda)=H_L^0+\sum_{b=1}^{d}\lambda_b V_{b,L},\qquad
 H_L^0=J\sum_{\langle ij\rangle} Z_i Z_j+h\sum_i X_i.
 \label{eq:ham}
\end{equation}
Here $d$ is fixed. Each $V_{b,L}$ is the restriction of a fixed Hermitian finite-range interaction with uniformly bounded local strength, i.e. the sum of term norms over supports containing any site is bounded uniformly in $L$ and site. Translation invariance of the perturbations is allowed but not required. For fixed $\lambda$, $\|H_L(\lambda)\|\le C_H N$ and the spectral width is at most $BN$, $B=2C_H$.

\begin{thm}[One-site work tail]\label{thm:main}
At $\lambda=0$, and also for Lebesgue-almost every fixed $\lambda\in\R^d$, there are $w>0$ and an increasing sequence $N_j=4^{k_j}$ such that, with $\Omega_j=\{W\ge wN_j\}$, the following hold.
\begin{enumerate}
\item At every fixed $0\le\beta<\infty$, the ideal operation obeys $e^{-C_\beta N_j}\le\Pp_{\beta,j}^A(\Omega_j)\le e^{-c N_j}$ for all sufficiently large $j$, for some positive constants.
\item For each prescribed $f$ as above, for Lebesgue-almost every $(\tau,a)\in(0,\infty)\times\R$, simultaneously for all $0\le\beta<\infty$,
\begin{equation}
\liminf_{j\to\infty}\frac{1}{N_j}\log
\frac{\Pp_{\beta,j}^{U}(\Omega_j)}{\Pp_{\beta,j}^{A}(\Omega_j)}\ \ge\ 0. \label{eq:main}
\end{equation}
The driven probabilities are consequently bounded above and below by exponentials $e^{-c' N_j}$ and $e^{-C'_\beta N_j}$, respectively, with positive constants.
\item For either protocol every fixed absolute work moment is bounded uniformly in the side length, not just on the displayed sequence.
\end{enumerate}
At the seed, one can take all dyadic squares. After deformation only a subsequence is asserted. The threshold and sequence are chosen before the temperature, duration and amplitude. The exceptional pulse set may depend on the fixed profile and Hamiltonian.
\end{thm}

In \eqref{eq:main}, for every $\epsilon>0$ the driven probability is eventually at least $e^{-\epsilon N_j}$ times the ideal probability at the \emph{same} $\beta$. It may be exponentially larger. No further thinning of the sequence is allowed in this comparison. First we prove the transfer for the positive-gap event without using spin geometry (Section~\ref{sec:transfer}). Section~\ref{sec:seed} supplies this sector, with an explicit rooted tree and a separate polynomial argument. Section~\ref{sec:bounds} proves the upper bounds, dimensional contrast and a consequence for subsequential pressures.

\paragraph{Relation to earlier work.}
Bouch used planar trees to prove an imaginary-time singularity \cite{bouch}. For the same Ising model and one-site $Z$, Cao counts sign-coherent growth and activation paths with doubled subtree factors \cite[Sec.~4.3 (arXiv IV.C), Eqs.~(30)--(34)]{cao}. Tasaki's revised Theorem~1.1 gives factorially many histories for every bond count on the infinite square lattice, not on prescribed spanning squares \cite{tasaki}. See also Shiraishi and Tasaki on other spin models \cite[Appendix~A.3]{st} and De et al.\ on boundary effects \cite{de}.

\begin{figure}[H]
\centering
\includegraphics[width=.96\linewidth]{figures/zero-area-profiles.pdf}
\caption{Two zero-area profiles. Left: the four-spin control uses $f(u)=(2u-1)\exp(4-1/[u(1-u)])$ for $0<u<1$, extended by zero. Right: $f(2u-1/2)$ has support $[1/4,3/4]$ and lies in $C_c^\infty(0,1)$. Shading marks the support. Only the left profile is used in the numerical check.}
\label{fig:pulses}\end{figure}

In drainage geometry, Colaiori et al.\ bound upstream-area moments for a dyadic Peano basin \cite[Sec.~3, Eqs.~(49)--(53)]{col}, and Balister et al.\ bound optimal drainage energy \cite[Theorem~4]{bal}; both grids allow diagonals. Bramson, Zeitouni and Zerner construct a stationary directed nearest-neighbor forest on the infinite square lattice with descendant-height tail $O(1/n)$ \cite[Theorem~2, Eq.~(3)]{bzz}. None gives a spin-transition probability.

Avdoshkin and Dymarsky bound integrated positive-frequency weight and, at infinite temperature, the two-sided tail; in one dimension the bound is superexponential \cite[Sec.~IV.B, Eqs.~(63)--(64)]{ad}. Their largest gap with a nonzero matrix element is expected to be extensive in chaotic systems \cite[Sec.~V, Eqs.~(68)--(69)]{ad}; its location does not lower-bound the total weight at exponential scale. Yu and Wei bound leakage from an initial eigenstate outside an extensive energy window set by the drive's total variation \cite[Theorem~1]{yw}, giving an upper bound also for cyclic drives.

Guarnieri, Eisert and Miller relate work fluctuations to the response spectrum and drive in linear response \cite[Eqs.~(7), (9), (12)]{gem}; Smacchia and Silva study a local quench at one-dimensional criticality \cite{ss}. For bounded time and strength, sublinear Dyson order suffices for exponentially small absolute error \cite[Lemma~5]{lw}\cite[Eqs.~(13)--(14)]{ksb}; polynomial approximation with a Remez inequality is also known \cite[Theorem~1.3]{yomdin}. Equation~\eqref{eq:main} instead gives a relative lower bound at finite amplitude, at the same temperature and on the same squares.

\section{Preserving a specified positive-gap event}\label{sec:transfer}
Use a fixed increasing subsequence of $4^k$ and finite-dimensional Hermitian $H_j$ with $\|H_j\|\le C_HN_j$. Let $A_j$ be a Hermitian contraction. Here its ideal weight means the sum in \eqref{eq:tpm} with $V=A_j$ even if $A_j$ is not unitary. In the square application $A_j$ is both Hermitian and unitary. Fix $w>0$ and let the positive-gap mask consist of all $(m,n)$ with $E_m-E_n\ge wN_j$. Suppose that its ideal weight at $\beta=0$ satisfies
\begin{equation}
 p_{0,j}:=\Pp_{0,j}^A(\Omega_j)\ge e^{-C N_j}
 \qquad\text{eventually.}\label{eq:base}
\end{equation}
With $D_j=\dim\mathcal H_j$, every thermal weight is at least $D_j^{-1}e^{-2\beta C_HN_j}$. Thus the corresponding weight $p_{\beta,j}\ge e^{-(C+2\beta C_H)N_j}$ eventually. No regularity of the level spacing is assumed.

\subsection{A weighted Fourier filter at lacunary scales}
Put $b=\int_0^1|f(u)|\,du>0$ and $\phi(z)=\int_0^1 f(u)e^{izu}\,du$. Although $\phi$ is rapidly decreasing on the real axis for smooth $f$, this does not give an exponential lower estimate at any specified sequence of real frequencies. Real zeros are allowed. The argument instead averages the \emph{logarithmic loss} in the event with its actual transition weights.

\begin{lem}\label{lem:filter}
Let $\nu_j$ be arbitrary probability measures on $[wN_j,BN_j]$, $0<w\le B<\infty$. For almost every $\tau>0$,
\[
 Q_j(\tau)=\int\left|\frac{\phi(\tau\omega)}{b}\right|^2\,d\nu_j(\omega)
 \quad\text{satisfies}\quad
 \lim_{j\to\infty}N_j^{-1}\log Q_j(\tau)=0 .
\]
\end{lem}
\begin{proof}
Write $h_f(x)=\log(b/|\phi(x)|)\in[0,\infty]$. The nonzero entire function $\phi$ is bounded by $b$ in the upper half-plane. Nonvanishing identically follows from Fourier uniqueness for compactly supported $L^1$ functions. Select $\gamma>0$ with $\phi(i\gamma)\ne0$. The logarithmic-integral argument of Paley--Wiener theory \cite{pw} gives
\begin{equation}
 \int_\R \frac{h_f(x)}{1+x^2}\,dx <\infty.\label{eq:logint}
\end{equation}
Indeed, apply the submean inequality for the log modulus of
$g(z)=\phi(i\gamma(1+z)/(1-z))/b$ on circles of radii tending to one about zero. Their averages of $-\log|g|\ge0$ are bounded above by $-\log|g(0)|$. Fatou's lemma yields this bound on the boundary. The image of normalized angle measure there has density $\gamma/[\pi(x^2+\gamma^2)]$, comparable to $(1+x^2)^{-1}$. Continuity of $\phi$ at every finite real argument justifies the boundary values, including infinite logarithmic loss at its zeros.

Let $0<t_0<t_1<\infty$ and $R_j(\tau)=\int h_f(\tau\omega)\,d\nu_j(\omega)$. By nonnegativity and the change of variable $x=\tau\omega$,
\begin{equation}
 \int_{t_0}^{t_1}\frac{R_j(\tau)}{N_j}\,d\tau
 \le \frac{1}{wN_j^2}
  \int_{t_0wN_j}^{t_1BN_j} h_f(x)\,dx.\label{eq:window}
\end{equation}
The windows on the right have multiplicity bounded by $1+\lfloor\log_4(t_1B/(t_0w))\rfloor$: their scale factors are distinct powers of four. Within each window $N_j^{-2}\le (1+t_1^2B^2)/(1+x^2)$ since $N_j\ge1$. Summing \eqref{eq:window} and using \eqref{eq:logint} gives $\sum_j R_j(\tau)/N_j<\infty$ almost everywhere on the interval. Cover $(0,\infty)$ by countably many such intervals. Jensen's inequality gives $1\ge Q_j\ge\exp(-2R_j)$, proving the claim.
\end{proof}
The almost-everywhere bound is on the weighted integral, not a pointwise lower bound on $|\phi|$ throughout a frequency band. Nothing here uses $\phi(0)\ne0$. The weights may be spread over exponentially many spectral pairs, and no individual pair has been selected to carry the event.

\subsection{The derivative of the propagator as a witness}
Fix one $\beta$ for now. In the Hilbert space of matrices with
$\langle X,Y\rangle_\beta=\tr(\rho_\beta X^\dagger Y)$, multiplication of each matrix entry by the indicator of the positive-gap mask is an orthogonal projection $\Pi_j$. In particular $\Pp_{\beta,j}^U(\Omega_j)=\|\Pi_j U\|_{2,\beta}^2$. Use in Lemma~\ref{lem:filter} the probability measure
\[
\nu_j=\frac{1}{p_{\beta,j}}\!
   \sum_{E_m-E_n\ge wN_j}p_{\beta,n}|(A_j)_{mn}|^2\,\delta_{E_m-E_n}.
\]
We ignore finitely many sizes if necessary to ensure $p_{\beta,j}>0$. In the interaction picture of $H_j$, differentiating \eqref{eq:evol} at $a=0$ gives
\[
 [\partial_a U(0,\tau)]_{mn}
  =-i\tau e^{-i\tau E_m}\phi(\tau(E_m-E_n))(A_j)_{mn}.
\]
From this point $U(a,\tau)$ denotes the endpoint, with its arguments amplitude and duration, not intermediate physical time. The derivative has masked norm
\begin{equation}
 d_j=\norm{\Pi_j\partial_a U(0,\tau)}_{2,\beta}
 =\tau b\sqrt{p_{\beta,j}Q_j(\tau)}.
 \label{eq:deriv}
\end{equation}
For almost all $\tau$, the positive quantity $d_j/\sqrt{p_{\beta,j}}$ has logarithm $o(N_j)$. Define $B_j=\Pi_j\partial_a U(0,\tau)/d_j$ and $F_j(a)=\langle B_j,U(a,\tau)\rangle_\beta$. This scalar function has
\begin{equation}
 F_j(0)=0,\qquad F'_j(0)=d_j,\qquad
 |F_j(a)|^2\le\Pp_{\beta,j}^{U(a,\tau)}(\Omega_j)
 \quad (a\in\R).
 \label{eq:witness}
\end{equation}
The first identity uses $w>0$: the diagonal free evolution misses the mask. The last uses only Cauchy--Schwarz inside the mask. The witness, which can depend on $j,\beta,\tau$, is not part of the experiment.

\subsection{Passing from the derivative to fixed amplitude}
A fixed absolute error in a first-order approximation is not useful at an exponentially small event weight. We keep the full analytic dependence. In the interaction picture, $A(u)=e^{i\tau uH_j} A_j e^{-i\tau uH_j}$ is a contraction. In the time-ordered Dyson expansion \cite{dyson}, the coefficient of $a^k$ is an integral over $0<u_1<\cdots<u_k<1$ of ordered $A(u_i)$ times $(-i\tau)^k\prod_i f(u_i)$ and a free unitary. Its operator norm is at most $K^k/k!$, $K=\tau b$, since the integral of the product of absolute values on the simplex is $b^k/k!$. The bound applies also to the scalar coefficients of $F_j$ by $\|X\|_{2,\beta}\le\|X\|$. In particular $F_j$ is entire in $a$ with constants independent of $j$.
 
\begin{lem}[Fixed-amplitude estimate]\label{lem:amp}
Let $N_j$ be a strictly increasing subsequence of $4^k$. Suppose $0<t_j\le1$, $t_j\ge e^{-c_0N_j}$ eventually, and $F_j(a)=\sum_{k\ge1} c_{jk}a^k$ has $|c_{jk}|\le K^k/k!$ with a common $K$. If
$\liminf_j N_j^{-1}\log(|F'_j(0)|/t_j)\ge0$, then for almost every real $a$,
\[
  \liminf_j N_j^{-1}\log(|F_j(a)|/t_j)\ \ge\ 0 .
\]
\end{lem}
\begin{proof}
Fix $I=[-A_*,A_*]$ with $A_*>0$ and $\epsilon>0$. Set $G_j=F_j/a$ with its removable value at zero, and truncate its Taylor expansion at degree $\ell_j=\lceil D N_j/\log N_j\rceil$. Write the truncation as $P_j$. Using the factorial bound for $c_{j,k+1}$ and the exponential series tail, with $B_*=\max(1,KA_*)$,
\[
 \sup_I|G_j-P_j|\le K e^{B_*}\frac{B_*^{\ell_j+1}}{(\ell_j+1)!}.
\]
Stirling's estimate and $\ell_j\log\ell_j/N_j\to D$ give a logarithm at most $-(D-o(1))N_j$. Choose $D>c_0+\epsilon+1$. For all large $j$, the error is smaller than $t_j e^{-\epsilon N_j}$, while the exact constant term satisfies $|P_j(0)|=|F'_j(0)|\ge t_j e^{-\epsilon N_j/4}$.

On the set $E_j=\{a\in I: |G_j(a)|\le t_j e^{-\epsilon N_j}\}$ we now have $|P_j|\le2t_j e^{-\epsilon N_j}$. Rotate the complex polynomial by the phase making its constant term positive and take the real part on the real axis. For a real polynomial $P$ of degree at most $\ell$ and $E\subset I$ of positive measure, the classical Remez inequality gives
\begin{equation}
  \sup_I |P|\le \left(\frac{4|I|}{|E|}\right)^\ell\sup_E|P|.
 \label{eq:remez}
\end{equation}
This form follows from the usual Chebyshev bound \cite[Thm.~1.1]{by}. Applying it to the rotated real part yields
\[
 |E_j|\le 4|I|\,2^{1/\ell_j}\exp\!\left(-\frac{3\epsilon N_j}{4\ell_j}\right)
 \le C_I N_j^{-\delta}
\]
for some $\delta>0$. The estimate is automatic for null sets. As $N_j$ increases geometrically the measures are summable. The first Borel--Cantelli lemma on the bounded interval $I$ excludes membership in $E_j$ eventually for almost every $a$, without an independence assumption. Taking countably many $\epsilon\downarrow0$ and expanding intervals $I$, and restoring the factor $|a|$ for $a\ne0$, proves the assertion.
\end{proof}

Apply the lemma to \eqref{eq:witness} with $t_j=\sqrt{p_{\beta,j}}$, for each good duration. By \eqref{eq:deriv} and Lemma~\ref{lem:filter}, its derivative meets the relative anchor hypothesis; the Gibbs lower bound gives $t_j\ge e^{-(C/2+\beta C_H)N_j}$. Squaring the witness estimate proves \eqref{eq:main} at fixed $\beta$. The success set is measurable: the event probabilities in the ratio are continuous in real $a,\tau$, and the liminf is measurable. Fubini therefore gives the full-measure statement for pairs. It remains to justify a single set of pairs for all temperatures. Intersect the full-measure sets for nonnegative rational $\beta$. On this intersection the driven event is nonzero eventually already at $\beta=0$, hence eventually positive at every finite $\beta$ by full support. Write $u_n^V=\sum_{m:E_m-E_n\ge wN_j}|V_{mn}|^2$. After cancellation of the Gibbs partition functions, the ratio compares $\sum_n e^{-\beta E_n}u_n^U$ with $\sum_n e^{-\beta E_n}u_n^A$. Each log derivative is a negative average of initial energies. The normalized log ratio is therefore $2C_H$-Lipschitz in $\beta$, uniformly in $j$ once both sums are positive. Approximating any finite $\beta$ by nonnegative rationals in the liminf proves \eqref{eq:main}. A comparison with the infinite-temperature probability alone would give a temperature-dependent exponential penalty, insufficient for the relative assertion. This proof does not supply a lower tail bound uniform as $\beta\to\infty$.

\section{An extensive sector for the ideal spin operation}\label{sec:seed}
Figure~\ref{fig:tree} illustrates the tree construction. The lower bound \eqref{eq:base} must concern the same volumes as the spectral gaps. A statement about arbitrarily large commutator orders in an already infinite system is not enough. We build one Pauli coefficient at the order $q=2N-1$ on the open square itself.

\begin{lem}[Dyadic spanning tree]\label{lem:tree}
For every dyadic side $L$ the square has a nearest-neighbor spanning tree $T_L$ such that for any root $r$ the subtree sizes $s_v$ (including $v$) satisfy $\sum_{v\in Q_L}\log s_v\le \kappa N$ for an absolute constant $\kappa$.
\end{lem}
\begin{proof}
Use the singleton for $L=1$. For $L=2m$ place four copies of $T_m$ in the quadrants, with a corner of each at the central plaquette. Join their four central corners by three sides of that plaquette forming a path. Contracting the four trees yields a path, so the joined graph is a tree. If $D_L$ is its diameter, $D_L\le 2D_m+3$, since every connection to another quadrant uses the same corner of each visited quadrant. Indeed an interquadrant path traverses child-tree edges only in its first and last quadrants; the intermediate connections meet at a single vertex in each quadrant. Induction gives $D_L\le3L-3$.

Let $S_L$ be the largest sum of log subtree sizes over choices of root in this tree. Root the child tree containing $r$ at $r$, and the others at their central corners. After the join, the only descendant lists that can grow in the root quadrant are on the path from its attachment corner to $r$, with at most $D_m+1$ vertices. In each other quadrant only its central corner can gain descendants. Each increase in a log subtree size is at most $\log N$. Consequently
\[
 S_L\le4 S_m+(D_m+4)\log N\le4 S_m+4L\log(L^2).
\]
Division by $L^2=4m^2$ gives an added cost of at most $4\log(L^2)/L$ per scale, uniformly in the final root. Summing gives $S_L/N\le8\log2\sum_{i\ge1}i2^{-i}=16\log2$. Sharp constants are not needed.
\end{proof}

\begin{figure}[H]
\centering
\includegraphics[width=.88\linewidth]{figures/dyadic-tree.pdf}
\caption{The first three joins of the dyadic spanning tree. At each size the three central edges (copper) connect four copies of the preceding tree. Only selected tree edges are drawn; the Ising Hamiltonian retains \emph{all} nearest-neighbor bonds.}
\label{fig:tree}\end{figure}

\paragraph{A coherent family of commutators.}
Use the normalized trace inner product $\langle X,Y\rangle_0=2^{-N}\tr X^\dagger Y$ and the unitary monomial basis $P_{x,z}=X^x Z^z$, $x,z\in\{0,1\}^N$. In $[hX_j,P_{x,z}]$ the coefficient of the monomial with $x_j$ toggled is $2h$ if $z_j=1$ and zero otherwise. In $[JZ_iZ_j,P_{x,z}]$ the coefficient with $z_i,z_j$ toggled is $-2J$ if $x_i\ne x_j$ and zero otherwise. Multiplying every basis element by $(-1)^{\sum_{j\in \mathcal B} z_j}$, where $\mathcal B$ is one color of the square, reverses every nonzero bond coefficient and no field coefficient. Every path of a given length from the same initial to the same final monomial therefore contributes with the same sign. All physical bonds are present in $H_L^0$.

Start with $A=Z_r$. The creation history uses a field commutator at each vertex (its activation) and a bond commutator on every parent-child tree edge. Require that the parent be activated before its outgoing edge and that each incoming edge precede its child's activation. The root is initially ready since $z_r=1$. When an edge is used the parent has $x=1$ and the child $x=0$. The untouched child receives $z=1$ and can then be activated. The later toggles of $z$ at an activated parent cannot turn off any outgoing bond, since the bond test uses $x$. By induction every order respecting the requirements is allowed. It gives the same endpoint monomial: all $x$ bits are one and $z_v=1$ exactly at vertices with an even number of children. Gauging and the fixed global phase of $(i\ad)^q$ do not affect the absolute coefficient.

The precedence relation is the rooted tree obtained by inserting an edge-event between each parent and child activation. It has $q=2N-1$ nodes. Its number of linear extensions is $q!$ divided by the product of event-subtree sizes: inductively, after the root one interleaves the extensions of its child subtrees by a multinomial coefficient. The root hook is $q$, the incoming edge hook for $v\ne r$ is $2s_v$, and its activation hook is $2s_v-1$. Therefore the denominator obeys
\[
 D_T=q\prod_{v\ne r} (2s_v)(2s_v-1)
 \le 4^N\prod_v s_v^2\le e^{C_TN},\qquad C_T=\log 4+2\kappa.
\]
Let $P_L$ be the Hermitian Pauli representative of the common endpoint (the monomial multiplied by a unit phase). No unselected path at the seed can cancel the selected ones. We obtain
\begin{align}
 \left|\langle P_L,(i\ad_{H_L^0})^q A\rangle_0\right|
 &\ge \frac{q!}{D_T}(2h)^N(2J)^{N-1} \notag\\
 &\ge q!\,(2\min(J,h))^q e^{-C_TN}. \label{eq:hook}
\end{align}

\paragraph{From the seed to almost every interaction.}
For a fixed direction in $\lambda$-space, let $H_L(t)=H_L^0+tV_L$ and put
\[
 p_L(t)=\langle P_L,(i\ad_{H_L(t)})^q A\rangle_0/q!.
\]
This is a real polynomial of degree at most $q$: each commutation supplies one affine factor and $i\ad_H$ preserves Hermiticity. The anchor value obeys $|p_L(0)|\ge b_0^q$ for a common $b_0>0$ by \eqref{eq:hook} and $N\le q$.
We claim
\begin{equation}
 \limsup_{k\to\infty}|p_{2^k}(t)|^{1/q}>0
 \quad\text{for almost every }t.\label{eq:deform}
\end{equation}
If the limsup were zero on a set $E$ of positive measure inside a bounded interval $I$ containing $0$, fix $0<\eta<b_0 |E|/(8|I|)$. The subsets on which $|p_{2^k}(t)|\le\eta^q$ for every $k\ge m$ increase to $E$ as $m\to\infty$ (intersect throughout with $E$). Some such set has measure at least $|E|/2$. Inequality~\eqref{eq:remez} would yield $b_0\le8|I|\eta/|E|$ by evaluation at zero, a contradiction. Cover the line by countably many $I$. The analogous bad set in $\R^d$ is Borel as it is given by a polynomial limsup. Polar-coordinate integration of the zero-measure radial sections proves the general assertion. Positivity is used only at the seed. Here the degree is of order $N$, unlike the effective degree $O(N/\log N)$ of the local-drive amplitude polynomial. The radial argument controls a limsup, not every sufficiently large size.

\paragraph{Selecting a positive-gap event.}
For almost every $\lambda$ choose $r_0>0$ strictly smaller than the limsup in \eqref{eq:deform} along its direction, and select the infinite sequence with normalized roots at least $r_0$. At the seed take the full sequence with $r_0=b_0$. The ideal even moment is
\begin{equation}
 \E^{A}_{0,L} W^{2q}
 =\|\ad_{H_L}^{q} A\|_{2,0}^2
 \ge (q!)^2 r_0^{2q}.\label{eq:moment}
\end{equation}
The identity follows by taking matrix entries in the eigenbasis; the inequality uses the single normalized Pauli coefficient. Hermiticity of $A$ gives symmetry of the infinite-temperature work law under interchange of $m,n$. Its moment generating function thus has only even terms, all nonnegative for real $s$. Since $\binom{2q}{q}\le4^q$, for $s>2/r_0$,
\[
 M_{0,L}^A(s)\ge (sr_0/2)^{2q}\ge e^{\alpha N}
\]
with fixed $\alpha>0$ on the selected sizes. Splitting the expectation at $wN$ yields
$M_{0,L}^A(s)\le e^{swN}+e^{sBN}\Pp_{0,L}^A(W\ge wN)$.
Take $0<w<\min(B,\alpha/s)$ to obtain \eqref{eq:base}, enlarging its constant to absorb a factor of two. The termwise Gibbs comparison preceding Lemma~\ref{lem:filter} gives the same $w$ and sequence for all finite $\beta$. The complete transfer proof in Section~\ref{sec:transfer} now applies.

Two distinctions matter here. General polynomials with an exponential anchor do not obey a corresponding root \emph{liminf}: take $p_j(t)=(1-t/r_j)^{q_j}$ with $r_j$ successively forming finer nets of $[1,2]$. Moreover, for a general unitary even moments do not select the positive-work direction. On $D=2^N$ energy levels $E_k=Nk/D$, the cyclic shift gives $W=N/D$ except at the wraparound, where $W=-N(1-1/D)$. A high even moment sees that rare negative transition, not a positive extensive one. This is an algebraic example, not a local lattice model. It explains the use of the directional mask for the driven protocol.

\section{Moment bounds, dimension and tilted pressures}\label{sec:bounds}
For fixed $\lambda$, decompose $H=\sum_X H_X$ with supports of size at most $k_*$ and $g_*=\sup_i\sum_{X\ni i}\|H_X\|<\infty$. Every term that survives a nested commutator intersects the support built so far. After $n$ terms that support has size at most $1+n(k_*-1)$. The sum of norms of candidate next terms is at most $g_*$ times this size. Starting from $\|A\|=1$ and using $\|[B,C]\|\le2\|B\|\,\|C\|$ at every step gives
\[
 \|\ad_H^n A\|\le (2g_*k_*)^n n!.
\]
Hence $A(s)=e^{sH}Ae^{-sH}$ is uniformly bounded in volume on closed disks $|s|\le s_0<1/(2g_*k_*)$. This is the local exponential-transition estimate underlying energy distribution bounds such as \cite{akl}. Equation~\eqref{eq:mgf} immediately bounds $M_\beta^A(s)$ there. For the driven operation conjugate the full evolution by $e^{sH}$: the unchanged $H$ still generates unitary free evolution in real time and the perturbation becomes $a f(u)A(s)$. The same time-ordered integral estimate gives
\begin{equation}
 |M_\beta^U(s)|\le \|e^{sH} U e^{-sH}\|\le
 \exp\big(|a|\tau b\,\|A(s)\|\big).\label{eq:upper}
\end{equation}
Bounds at $s_0$ and $-s_0$ control $\E e^{s_0|W|}$ since $e^{s_0|W|}\le e^{s_0W}+e^{-s_0W}$. This gives bounded absolute moments of all fixed orders at all volumes. Markov's inequality at $s_0$ gives the upper exponential tail bound for both operations and completes Theorem~\ref{thm:main}.

There is also a direct physical bound without a commutator series. Differentiating $U(u)^\dagger[H+a f(u)A]U(u)$ cancels the commutator of the instantaneous Hamiltonian with itself. As $f(0)=f(1)=0$,
\[
 U^\dagger H U-H=a\int_0^1 f'(u)U(u)^\dagger A U(u)\,du,\qquad
 \|U^\dagger H U-H\|\le |a|\operatorname{TV}(f).
\]
Its Gibbs expectation is the TPM mean. Because $[H,\rho_\beta]=0$, expansion of its square also gives the TPM second moment. This identity does not extend to arbitrary powers.

\paragraph{Chains and strips.}
For a one-dimensional chain of fixed local dimension with uniformly bounded finite-range interactions, finite-volume complex-time locality bounds $\|A(s)\|$ by a volume-independent constant at each fixed real $s$ for a norm-one observable supported in an interval of fixed length \cite[Thm.~2.3 and finite-range specialization]{pp}. One can extend an interval Hamiltonian by zero interactions outside the interval; the locality estimates depend on the local strength, range and support size, not the position of the support or the interval length. For a fixed-width ladder group each column into one spin of fixed dimension. This preserves uniform bounds on range, local strength and the support size of the drive. The argument of \eqref{eq:upper} then works at every fixed $s>0$. Consequently for every $w>0$ and either operation
\[
 \limsup_{N\to\infty}\frac{1}{N}\log\Pp_{\beta,N}(W\ge wN)\le -s w
 \quad\text{for each fixed }s>0,
\]
so the limsup is $-\infty$. The limit in volume is taken at fixed bias before sending $s$ to infinity; the prefactor may depend on $s$ and on the fixed width. No bound uniform in growing widths is used.

\paragraph{A threshold for each cluster pressure.}
Fix a finite $\beta$ and one of the protocols of Theorem~\ref{thm:main} with its lower-event bound. Put $F_j(s)=N_j^{-1}\log M_{\beta,j}(s)$. Since $|W|\le BN_j$, these functions are convex and $B$-Lipschitz on $\R$, with $F_j(0)=0$. Every such sequence has a further subsequence converging uniformly on compact sets. The limit $F$ vanishes on $[-s_0,s_0]$: use the upper bounds above, and Jensen's lower bound $\log M(s)\ge s\E W$ with a uniformly bounded mean. The lower tail estimate gives $F(s)\ge sw-C'$ for all $s>0$ with $C'$ finite. Thus $F$ is eventually positive. Jensen's lower bound also gives $F(s)\ge0$ for every fixed real $s$. By convexity and continuity its zero set on the positive half-line is $[0,s_c]$ for some $0<s_c<\infty$. The endpoint $s_c$ is determined by $F$. We do not show that different subsequential limits have the same threshold, that $F_j$ converges along ordinary volumes, or that a sharp large-deviation principle holds.

\section{Finite checks and scope}
One check of the tree coefficients uses integer arithmetic at $J=h=1$. With a breadth-first spanning tree rooted at a corner of a $2\times2$ square, the seven events have 15 allowed orders. The endpoint coefficient from the full commutator recursion has magnitude $1920=15\cdot2^7$. The fourteenth moment is $2\,214\,051\,840$, exceeding $1920^2$. On the $3\times2$ and $4\times2$ rectangles the analogous coefficients are $1\,382\,400$ and $2\,012\,774\,400$. These small rectangles check the algebra, not the asymptotic probability.

As a separate pulse check, let $g(u)=\exp(4-1/[u(1-u)])$ for $0<u<1$, extended by zero. The profile $f(u)=(2u-1)g(u)$ has zero area by reflection. This flat-ended test profile has support $[0,1]$; it is not compactly supported \emph{inside} $(0,1)$. The control below uses this flat-ended profile, not an interior-supported one. For an example within the theorem, take $\widetilde f(u)=f(2u-1/2)$ with $f$ extended by zero: its support is $[1/4,3/4]$ and its area is still zero. No numerical results for $\widetilde f$ are used here. In the finite test with the uncompressed $f$ on four spins at $a=0.7$ and $\tau=0.9$, including $Y$ fields and antisymmetric $XY$ couplings in the background, the computed norm of the energy-change operator was $0.0951$, compared with the bound $0.5677$ (Figure~\ref{fig:control}). A centered amplitude derivative at a positive-gap pair agreed with the Fourier formula to relative error below $2\times10^{-8}$. The code, interaction coefficients and reference outputs accompany the paper. No fit to thermodynamic data enters the proof.

\begin{figure}[!htbp]
\centering
\includegraphics[width=.96\linewidth]{figures/finite-work-control.pdf}
\caption{Four-spin check with the flat-ended zero-area profile, $a=0.7$ and $\tau=0.9$. The computed $\|U^\dagger H U-H\|$ is below $|a|\operatorname{TV}(f)$, but neither quantity caps a TPM outcome. For $W\ge 0.6N=2.4$ (arrow), the computed total probability at $\beta=0$ is $8.26\times10^{-5}$. This single-volume check does not measure an asymptotic rate.}
\label{fig:control}\end{figure}

The measure statements fix the pulse profile first. At zero amplitude no transition is possible. On the family $H_L(t)=(1-t)H_L^0$, even an arbitrary drive cannot produce TPM work at $t=1$, since the measured Hamiltonian vanishes. The argument gives neither a uniform neighborhood of good parameters nor a selection rule for an experiment. A small operator-norm error is not sufficient: a rotation by angle $\arcsin(e^{-N/2})$ has transition probability $e^{-N}$, yet replacing it by the identity removes that transition. Finally, fixed finite inverse temperatures exclude a zero-temperature or joint temperature-volume limit. The externally prescribed field is not a model of an autonomous finite-energy battery, and the tail estimates do not imply thermalization or typical extensive heating.

\clearpage
\section*{AI disclosure}
Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.


\begin{thebibliography}{99}
\bibitem{bouch} G. Bouch. Complex-time singularity and locality estimates for quantum lattice systems. \arx{1011.1875}.
\bibitem{cao} X. Cao. A statistical mechanism for operator growth. \emph{J. Phys. A} \textbf{54}, 144001 (2021). \arx{2012.06544}.
\bibitem{st} N. Shiraishi and H. Tasaki. The $S=1/2$ XY and XYZ models on the two or higher dimensional hypercubic lattice do not possess nontrivial local conserved quantities. \arx{2412.18504v2}, Appendix A.3.
\bibitem{ad} A. Avdoshkin and A. Dymarsky. Euclidean operator growth and quantum chaos. \emph{Phys. Rev. Research} \textbf{2}, 043234 (2020). \arx{1911.09672}.
\bibitem{de} A. De, U. Borla, X. Cao and S. Gazit. Stochastic sampling of operator growth dynamics. \emph{Phys. Rev. B} \textbf{110}, 155135 (2024). \arx{2401.06215}.
\bibitem{ss} P. Smacchia and A. Silva. Work distribution and edge singularities for generic time-dependent protocols in extended systems. \emph{Phys. Rev. E} \textbf{88}, 042109 (2013). \arx{1305.2822}.
\bibitem{pw} R. E. A. C. Paley and N. Wiener. \emph{Fourier Transforms in the Complex Domain}. American Mathematical Society Colloquium Publications, vol. 19 (1934).
\bibitem{dyson} F. J. Dyson. The radiation theories of Tomonaga, Schwinger, and Feynman. \emph{Phys. Rev.} \textbf{75}, 486--502 (1949). \href{https://doi.org/10.1103/PhysRev.75.486}{doi:10.1103/PhysRev.75.486}.
\bibitem{by} A. Brudnyi and Y. Yomdin. Norming sets and related Remez-type inequalities. \emph{J. Aust. Math. Soc.} \textbf{100}, 163--181 (2016). \arx{1312.6050}.
\bibitem{akl} I. Arad, T. Kuwahara and Z. Landau. Connecting global and local energy distributions in quantum spin models on a lattice. \emph{J. Stat. Mech.} 033301 (2016). \arx{1406.3898}.
\bibitem{pp} D. P\'erez-Garc\'ia and A. P\'erez-Hern\'andez. Locality estimates for complex time evolution in 1D. \emph{Commun. Math. Phys.} \textbf{399}, 929--970 (2023). \href{https://doi.org/10.1007/s00220-022-04573-w}{doi:10.1007/s00220-022-04573-w}.
\bibitem{tasaki} H. Tasaki. Trees that can be grown in \textquotedblleft too many\textquotedblright\ ways: Bouch's construction and a bound for every size. \arx{2412.16912v4}.
\bibitem{col} F. Colaiori, A. Flammini, A. Maritan and J. R. Banavar. An analytical and numerical study of optimal channel networks. \arx{cond-mat/9610004}.
\bibitem{bal} P. Balister et al. River landscapes and optimal channel networks. \emph{Proc. Natl. Acad. Sci. USA} \textbf{115}, 6548--6553 (2018). \href{https://doi.org/10.1073/pnas.1804484115}{doi:10.1073/pnas.1804484115}.
\bibitem{bzz} M. Bramson, O. Zeitouni and M. P. W. Zerner. Shortest spanning trees and a counterexample for random walks in random environments. \emph{Ann. Probab.} \textbf{34}, 821--856 (2006). \arx{math/0501533}.
\bibitem{yw} H. Yu and T.-C. Wei. Universal energy-space localization and stable quantum phases against time-dependent perturbations. \emph{Nat. Commun.} (2026). \href{https://doi.org/10.1038/s41467-026-75465-z}{doi:10.1038/s41467-026-75465-z}.
\bibitem{gem} G. Guarnieri, J. Eisert and H. J. D. Miller. Generalised linear response theory for the full quantum work statistics. \arx{2307.01885}.
\bibitem{lw} G. H. Low and N. Wiebe. Hamiltonian simulation in the interaction picture. \arx{1805.00675}.
\bibitem{ksb} M. Kieferov\'a, A. Scherer and D. W. Berry. Simulating the dynamics of time-dependent Hamiltonians with a truncated Dyson series. \arx{1805.00582}.
\bibitem{yomdin} Y. Yomdin. Remez-type inequality for smooth functions. \arx{1306.3641}.
\end{thebibliography}
\end{document}